\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,microtype}
\usepackage[a4paper,textwidth=146mm,textheight=235mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{ink}{HTML}{174F59}
\definecolor{rust}{HTML}{984421}
\hypersetup{bookmarksnumbered=true,colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink,
pdftitle={Contract Reachability with a Budget of Nonimproving Deals},
pdfauthor={Yutong Zhang and Yaoran Yang}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\CC}{\mathcal C}
\newcommand{\SSw}{\mathcal S}
\newcommand{\OO}{\mathcal O}
\newcommand{\F}{\mathcal F}
\newcommand{\Ham}{\operatorname{Ham}}

\newcommand{\sat}{\mathsf{goal}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Reach}{\mathsf{Reach}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\title[Contract reachability]{Contract Reachability with a Budget of Nonimproving Deals}
\author[Y. Zhang]{Yutong Zhang}
\author[Y. Yang]{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{}

\begin{document}
\begin{abstract}
An allocation is a vertex of a graph whose edges are bilateral transfers or swaps. An edge costs one if it fails to increase total utility and zero otherwise. Given utility circuits, allocations $s,t$ with total welfare $W(t)>W(s)$, and a budget $b$, we ask whether an $s$--$t$ path costs at most $b$. Dunne and Chevaleyre proved $\PS$-completeness for strictly improving paths of single transfers or single swaps. We prove $\PS$-completeness for every fixed positive $b$ and for binary input budgets, resolving a conjecture of Dunne, Wooldridge and Laurence. The result holds for bounded transfers, swaps, and their union, even when transfers have no size limit. For two agents and a fixed transfer cap where applicable, let $d$ be the distance ignoring costs. A budget of $d-1$ always suffices when $d$ is finite. At $d-2$ the problem remains $\PS$-complete even for fixed $d\ge2$. One extra unit of budget can reduce the shortest feasible path from exponential length to $d$. Requiring length $d$ gives an $\NP$-complete problem for each fixed budget and for the variable budget $d-2$.
\end{abstract}
\maketitle

\section{The conjecture and the decision problem}
A reduction for strictly improving paths can assign low welfare to all allocations outside an encoding. If an off-code allocation is adjacent to a code, one nonimproving deal can reach it. The question is how to preserve the reduction when a path may use $b$ such deals.

\lead{The conjecture.}
The last substantive paragraph of Dunne, Wooldridge and Laurence \cite[p.~45, \S5]{dwl} proposes allowing a limited number of irrational deals provided the final allocation improves on the initial one. It also proposes allowing bilateral swaps. The authors write, \textquotedblleft We conjecture, however, that even these degrees of freedom will continue to yield decision questions that are intractable.\textquotedblright{} The preceding paragraph specifies the target, and Definition~8 fixes the transfer cap externally. The conjecture leaves the budget function and complexity class open.

\lead{Budgeted reachability.}
Keep the prescribed endpoints and utility representation of \cite[Definitions 1--3, 5--6, 8 and 10]{dwl}. For a move family $\F$ and an integer $b\ge0$, decide
\begin{equation}\label{eq:reach}
 \begin{aligned}
 \Reach_{\F,b}(s,t)
 &\iff \exists\,\ell\ge1,\ P_0,\ldots,P_\ell\quad\text{such that}\\[-2pt]
 &\qquad P_0=s,\quad P_\ell=t,\quad (P_{j-1},P_j)\in\F\quad(1\le j\le\ell),\\
 &\qquad \sum_{j=1}^{\ell}\one[W(P_j)\le W(P_{j-1})]\le b .
 \end{aligned}
\end{equation}
Here $W$ denotes total utility, $W(t)>W(s)$, and the length $\ell\ge1$ is arbitrary. We consider transfers, swaps, and their union, both for fixed $b$ and for $b$ given in binary. The strict case $b=0$ includes the problems of \cite[Theorem 14]{dc}. Section~\ref{sec:geo} studies the additional length constraint in \cite[Definition 16]{dwl}.

\subsection{Semantics and encoding}
There are $N\ge2$ agents and $m$ distinct indivisible goods. An allocation $P=(P_i)_{i=1}^N$ partitions the goods into labeled bundles, which may be empty. Agent $i$ has a utility $u_i$ on its own bundle and $W(P)=\sum_i u_i(P_i)$. Each utility is given by a Boolean circuit on the $m$ incidence bits of a bundle. Under the encoding of \cite[Definition~10]{dwl}, the output integer $z_i$ gives the value $z_i/m$. The promise implies $m\ge1$. Multiplying all utilities by $m$ preserves every welfare comparison. Conversely, a circuit for an integer utility $u_i$ can output $m u_i$ in this encoding. Our circuits have polynomial size and polynomial output bit length.

For distinct allocations, individual rationality (IR) means that balanced payments give each changing agent a strict net gain. An unchanged agent may pay zero, otherwise it too must gain. Summing net gains gives $W(Q)>W(P)$. Conversely, write $\Delta_i=u_i(Q_i)-u_i(P_i)$ and split $W(Q)-W(P)>0$ equally among the changing agents. For the set $A$ of changing agents, charge each $i\in A$ the payment $\Delta_i-(W(Q)-W(P))/|A|$ and charge the others zero. The payments sum to zero and every agent in $A$ gains the same positive amount. Thus the charge in \eqref{eq:reach} counts precisely the non-IR deals, including ties \cite[Fact 4]{dwl}.

An edge of $\CC_k$ transfers a nonempty set of at most $k$ goods from one agent to another. Write $\OO=\CC_1$. An edge of $\SSw$ exchanges one good for one good between distinct agents, as in Sandholm \cite[Definition 4]{sand}. We use
\[
       \F\in\{\CC_k,\ \SSw,\ \CC_k\cup\SSw\},\qquad 1\le k\le m.
\]
The cap only applies to transfers. A constant cap larger than a small ground set has the effect of $m$. Write $d=d_\F(s,t)$ for the minimum number of legal moves from $s$ to $t$ ignoring welfare, with $d=\infty$ if no path exists. A path of length $d<\infty$ is a geodesic. Pure swaps preserve every bundle size. Conversely equal size vectors suffice, since a permutation of the goods in labeled slots is a product of transpositions, and within-agent transpositions can be omitted.

\lead{Dynamic logic.}
Following the model-checking perspective of Endriss and Pacuit \cite[\S5.2]{ep}, use the finite allocation graph as a Kripke structure. Let $I$ be its strictly improving edges, $J$ the other legal edges and $\sat$ true just at $t$. In propositional dynamic logic for fixed $b$, set
\[
 \varphi_0=\langle I^*\rangle\sat,\qquad
 \varphi_{j+1}=\langle I^*\rangle(\sat\lor\langle J\rangle\varphi_j).
\]
Splitting a path at its first $J$ edge proves $s\models\varphi_b$ iff \eqref{eq:reach}, by induction in both directions. For a binary input budget, augment the succinct graph with a counter of $\lceil\log_2(b+1)\rceil$ bits recording the remaining budget.

\subsection{Prior results}
Dunne, Wooldridge and Laurence \cite[Theorems 12, 14, 15]{dwl} proved hardness for strict transfers, including caps depending on $m$. Their shortest-path argument on p.~43 uses an input budget set to zero. Dunne and Chevaleyre \cite[Theorem 14, pp.~131--133]{dc} proved $\PS$-completeness for strict single transfers and strict single swaps. Their swap encoding already excludes one-way transfers by assigning low scores off a fixed cardinality layer. For $b>0$, a transfer can leave that layer at cost one.

Dunne \cite[p.~76]{ext} asked how the available budget changes witness length and universal implementability. We return to both questions in Section~\ref{sec:conseq}. Recent work also studies local exchanges under inequality objectives \cite{sde} and paths on which every allocation is envy-free up to one good \cite{fair}. In \eqref{eq:reach} the cost of a move depends on the welfare difference between its endpoints.

\section{Main result and basic reductions}\label{sec:main}
\begin{theorem}\label{th:main}
For each of the three move families, the following hold under polynomial-time many-one reductions.
\begin{enumerate}
\item For every fixed integer $b\ge0$, \eqref{eq:reach} is $\PS$-complete. For both families allowing transfers, this holds for every prescribed polynomial-time computable cap $1\le k(m)\le m$, including $k(m)=m$. Within each family the reduction is independent of the cap.
\item For swaps alone, or for either transfer family with fixed cap $k$, two agents suffice for hardness. For every fixed integer $c\ge2$, the restriction $d=b+c$ is $\PS$-complete both for every fixed $b$ and for a variable input budget $b$. In particular, this holds at $b=d-2$. For all three families, $d<\infty$ and $b\ge d-1$ guarantee a positive answer.
\item The problem is $\PS$-complete with a binary input budget, even if required to be positive. For either transfer family the fixed-budget and binary-budget results also hold when $k$ is part of the input.
\end{enumerate}
All lower bounds hold with nonnegative integer utilities that vanish at the empty set and strictly increase under proper inclusion.
\end{theorem}

\begin{proof}[Proof of the upper bounds and the guarantee]
A repeated allocation can be spliced out with its intervening cycle, since the charge of every remaining edge is unchanged. A simple witness has fewer than $N^m$ edges. For a deterministic space bound recursively test for a path of length at most $2^j$ and cost at most $q$. At $j=0$, test equality or a single affordable edge. Otherwise enumerate a midpoint and an integer $0\le q'\le q$, testing the two halves with bounds $(j-1,q')$ and $(j-1,q-q')$. Splitting after at most $2^{j-1}$ steps and concatenating prove the recurrence. Depth $m\lceil\log_2 N\rceil$ suffices. A frame stores the two endpoints, a midpoint, and polynomially many counter bits. To check $d=b+c$, test reachability without costs within $b+c$ steps and within $b+c-1$ steps. The first test must succeed and the second fail. Split each length bound $L\ge2$ into $\lfloor L/2\rfloor$ and $\lceil L/2\rceil$ in the same recursion, with equality as the base case for $L=0$. Finally a geodesic to a strictly better target has at least one increasing edge by telescoping. Its cost is at most $d-1$.
\end{proof}

\begin{lemma}\label{lem:shift}
Suppose a score is the sum of signed local integer circuits $v_i(P_i)$. It can be realized up to a constant by utilities as in Theorem~\ref{th:main}, with polynomial overhead.
\end{lemma}
\begin{proof}
Choose an integer $H$ larger than the range width of each $v_i$, using their bit widths. Set $u_i(X)=H|X|+v_i(X)-v_i(\varnothing)$. Every proper inclusion increases this value by at least one. Its sum differs from the score by $Hm-\sum_i v_i(\varnothing)$, independent of the allocation. For two agents, any score of the first bundle suffices, by taking $v_2=0$.
\end{proof}

\begin{lemma}\label{lem:base}
Given a circuit $f\colon\{0,1\}^n\to\mathbb N_0$ and strings $x_0,x_1$ with $f(x_1)>f(x_0)$, it is $\PS$-hard to decide whether a path of single-bit flips from $x_0$ to $x_1$ increases $f$ strictly at every step.
\end{lemma}
\begin{proof}
Use the hard instances of \textsc{1-Path} in \cite[Theorem 13]{dc}. A move reassigns one good to a different agent, and the integer potential $\sigma$ satisfies $\sigma(P^{(t)})>\sigma(P^{(s)})$ for the prescribed target and start. Shift $\sigma$ by a common constant so that all its values are positive. We give the encoding underlying \cite[Theorem 14(b)]{dc}.

Use one coordinate for each good--agent pair. A code has one $1$ per good, marking its owner. Give the code of $P$ score $2\sigma(P)$. An intermediate word marks two owners for exactly one good and one owner for each other good. Deleting one of the two marks gives one of two codes $P,Q$. Give this word score $\sigma(P)+\sigma(Q)$, and all other words score zero. Thus for $m'$ goods the two positive layers have weights $m'$ and $m'+1$.

Every edge of the cube with two positive endpoints joins a code to an intermediate word, and each intermediate word has just its two completions as positive neighbors. A strict passage from $P$ to $Q$ through that word is possible exactly when $\sigma(P)<\sigma(Q)$. A path from the start cannot enter the zero layer. Inserting or deleting the intermediate words proves both directions. Checking the marks, recovering the completions, and evaluating the two potentials take polynomial-size circuits constructible in polynomial time.
\end{proof}

\section{Two agents and the last hard budget}\label{sec:radius}
For a circuit $g$ and two strings $u,v$ with $g(v)>g(u)$ let $L_g(u,v)$ denote the length of a shortest strictly increasing cube path, or infinity. Write $L_b(s,t)$ for the shortest legal path in \eqref{eq:reach}, using the same convention. The next construction fixes the Hamming distance between the endpoints while preserving the length of the shortest improving path up to an additive term.

\begin{lemma}\label{lem:compress}
For any integer $c\ge2$, an instance of Lemma~\ref{lem:base} has a transformation to a circuit $g$ on $n+c+1$ bits with
\[
 \Ham(u,v)=c,\qquad
 L_g(u,v)=L_f(x_0,x_1)+c+2+\Ham(x_0,x_1).
\]
The transformation takes polynomial time in the input size and $c$.
\end{lemma}
\begin{proof}
Write a string as $(x,p,z)$ with $p$ of length $c$ and $z$ one bit. Use disjoint integer intervals for rows 1 through 4, in increasing order. The last column orders the scores in each interval. Assign every unlisted string a score below row 1.
\[
\begin{array}{lll}
\toprule
\text{row} & \text{strings} & \text{order within the row}\\
\midrule
1 &(x,0^c,0) & f(x)\\
2 &(x_1,1^j0^{c-j},1),\quad 0\le j<c & j\\
3 &(x,1^c,1) & n-\Ham(x,x_0)\\
4 &(x_0,1^c,0) &\text{singleton}\\
\bottomrule
\end{array}
\]
Take $u=(x_0,0^c,0)$ and $v$ the last row. Offsets by multiples of $2^w+n+c+1$ suffice for a $w$-bit $f$. Leaving row 1 requires $x=x_1$ and a flip of $z$. Indeed row 3 differs in at least $c+1$ control bits and row 4 in $c\ge2$. Row 2 is an induced path, with its only forward exit at $j=c-1$ into row 3 at $x_1$. Reaching row 4 requires resetting $x$ to $x_0$ in row 3 and flipping $z$. Every increasing reset flips exactly one incorrect bit per step, and any order works. The required transitions therefore add precisely the displayed length.
\end{proof}

\begin{lemma}\label{lem:rad}
Let $g$ be an integer circuit on $q$ bits with $g(v)>g(u)$ and let $b\ge0$ be an integer. There is a two-agent construction on $h(b+q)$ goods, computable in time polynomial in the circuit size and the numerical values of $q,b,h$, whose endpoints satisfy
\begin{align}
 d_\F(s,t)&=b+\Ham(u,v),\label{eq:dist}\\
 L_b(s,t)&=b+L_g(u,v).\label{eq:length}
\end{align}
Here $h$ and the two codewords for a single bit are given below.
\[
\begin{array}{lll}
\toprule
\F&h& E(0),E(1)\\
\midrule
\OO&1&0,\ 1\\
\SSw\ \text{or}\ \OO\cup\SSw&2&01,\ 10\\
\CC_k\ \text{or}\ \CC_k\cup\SSw,\quad k\ge2 & k &0^k,\ 1^k\\
\bottomrule
\end{array}
\]
\end{lemma}
\begin{proof}
Identify allocations with the incidence strings of the first bundle and extend $E$ by concatenation. Each move changes at most $h$ physical coordinates. A logical bit flip always has a one-move implementation. Hence two distinct codewords are adjacent exactly when their logical words differ in one bit. This proves \eqref{eq:dist} for
\[
 s=E(0^b u),\qquad t=E(1^b v).
\]
For any physical string $y$, including malformed ones, put $D(y)=\ceil{\Ham(s,y)/h}$. One move changes $D$ by at most one. Use Lemma~\ref{lem:shift} on the score
\begin{equation}\label{eq:score}
 V(y)=
 \begin{cases}
 -D(y) & D(y)\le b,\\
 -b+(b+1)(g(x)-g(u)) & D(y)>b,\quad y=E(1^b x),\\
 -b-1 & \text{otherwise}.
 \end{cases}
\end{equation}
Since $g(v)-g(u)\ge1$, we have $V(t)=-b+(b+1)(g(v)-g(u))\ge1>V(s)$.

On a feasible path the first visit to layer $j$ for $1\le j\le b$ comes from layer $j-1$. The score falls from $1-j$ to $-j$, so these visits use all $b$ units of budget (Figure~\ref{fig:exit}). At the first exit from $D\le b$ the previous score is $-b$. No budget remains. The new state must therefore be $E(1^b x)$ with $g(x)>g(u)$ and
\[
 b+1=D(E(1^b x))=b+\Ham(u,x).
\]
This decodes the first strictly improving edge from $u$, regardless of how the physical prefix was traversed. The path can never reenter the ball, because the first return would have score $-b$. Every remaining step is between codes, changes one logical bit and increases $g$. An exit at time $r\ge b+1$ on a witness of length $\ell$ gives a strict logical path of length $1+\ell-r\le\ell-b$.

Conversely, change the $b$ prefix blocks consecutively, spending exactly $b$ exceptions. Follow the strict logical path by whole-block moves. After leaving $u$ it cannot revisit $u$, so every remaining state uses the second line of \eqref{eq:score}. This proves \eqref{eq:length}, also for $b=0$ and for infinite minima. The score uses a population count, block comparisons and one evaluation of $g$, all polynomial in the explicit construction size.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[ink!6,rounded corners=4pt] (-.65,-.83) rectangle (6.75,1.04);
\draw[ink,densely dashed] (7.07,-.84)--(7.07,1.03);
\node[ink] at (3.05,.72){$D\le b$};
\node[ink] at (10.2,.72){$D>b$};
\foreach \x/\lab/\val in {0/0/0,1.7/1/{-1},4.2/{b-1}/{1-b},6/b/{-b}}{
\node[circle,draw=ink,fill=white,minimum size=7mm,inner sep=2pt] at (\x,0){$\lab$};
\node at (\x,-.58){$\val$};}
\draw[->,very thick,rust] (.4,0)--(1.29,0);
\draw[->,very thick,rust] (4.72,0)--(5.59,0);
\node at (2.95,0){$\cdots$};
\draw[->,thick,ink] (6.41,0)--(8.10,0);
\node[draw=ink,rounded corners=3pt,inner sep=4pt] (x) at (8.97,0){$E(1^b x)$};
\node at (8.97,-.58){$g(x)>g(u)$};
\draw[->,thick,ink] (x.east)--(11.19,0) node[midway,above]{$I^*$};
\node[draw=ink,circle,minimum size=7mm] at (11.65,0){$t$};
\end{tikzpicture}
\caption{First exit in Lemma~\ref{lem:rad} for $b\ge4$. Circles show layer indices, with scores below. The first exterior code on a feasible path represents an improving neighbor of $u$.}
\label{fig:exit}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:main}, part 2]
Compose Lemmas~\ref{lem:base}, \ref{lem:compress} and \ref{lem:rad}. For fixed $h,c$ one can prescribe any fixed budget or choose, for example, $b=n$. In each case the construction is polynomial and has $d=b+c$. By \eqref{eq:length} and Lemma~\ref{lem:compress}, $L_b(s,t)<\infty$ exactly when $L_f(x_0,x_1)<\infty$. Section~\ref{sec:main} gives membership.
\end{proof}

\section{Transfers of arbitrary size}\label{sec:guards}
If $k$ grows with $m$, the block code can require $k(b+q)>m$ goods. We use auxiliary agents to force all $b$ nonimproving moves to occur outside the two agents that simulate the cube path.

\begin{lemma}\label{lem:core}
For every cap, the strict instance from Lemma~\ref{lem:base} can be represented on $2n$ goods held by two active agents. A single score $F$ of the first active bundle suffices. The same construction works for every cap within a family.
\end{lemma}
\begin{proof}
Use $n$ pairs of goods. A code $X(x)$ contains one good per pair according to bit $x_i$ and has score $2f(x)+2$. The endpoints encode $x_0,x_1$. When swaps are available, give all noncodes zero. Distinct codes have equal size, excluding one-way moves between them. A swap between codes changes exactly one bit, and every such change is possible.

For transfers alone add a second layer of sets with exactly one pair empty and all other pairs represented once. Such a set is the intersection of exactly two neighboring completions $X(x),X(y)$. Give it score $f(x)+f(y)+2$. All other sets have score zero. A transfer connects comparable sets. Within the two positive layers its only possible edges are the two single-good inclusions at each intersection. Indeed equal-sized distinct sets are incomparable and the two layers differ by one in size. The intersection score is the arithmetic mean of the endpoint scores. A strict passage therefore exists exactly in the increasing direction and ties allow none. From any code, zero-score sets are inaccessible on a strict path. Projecting a path or inserting the intersections proves equivalence.
\end{proof}

\begin{lemma}\label{lem:guard}
Given the active instance of Lemma~\ref{lem:core} and a unary budget $b$, there is a reduction to \eqref{eq:reach} with $O((b+1)n)$ goods and agents. The reduction does not inspect the cap.
\end{lemma}
\begin{proof}
Call the $2n$ original goods active. Add $b$ pairs of guards and $K$ pairs of reward agents. Each new agent initially holds its own distinct new good. In each new pair, the target exchanges the two goods if swaps are available. For transfers alone the first agent sends its good to the second. Each pair can thus reach its target in one legal deal. The active endpoints are those of Lemma~\ref{lem:core}.

For any allocation let $r$ count the guards whose entire bundle differs from their initial singleton. Let $\lambda$ count active goods held outside the two active agents. Let $a$ count reward pairs in which the second agent holds the initial good of the first. In particular the reward per pair is counted just once. For $0\le F\le R$ with $R$ an integer circuit bound, put
\[
 T=R+1,\quad B=5T,\quad M=(10n+5)T,\quad
 K=2b(10n+5)+1 .
\]
Take the score
\begin{equation}\label{eq:guards}
 V(P)= F(P_1\cap G)-B\lambda-Mr+Ta ,
\end{equation}
where $G$ is the set of active goods. Each term is a sum of local contributions. For example, each outside agent counts the active goods in its own bundle. Lemma~\ref{lem:shift} therefore applies. Initially $r=\lambda=a=0$. Finally $r=2b,\lambda=0,a=K$. The net change from the two auxiliary groups is $KT-2bM=T>0$. The active score also increases at the endpoints.

A bilateral move can raise $r$ by at most two and $a$ by at most two. Any increase of $r$ forces a strict loss since
\[
        \Delta V\le R+2nB+2T-M<0.
\]
Consequently on a feasible path
\[
 2b=\sum_j\Delta r_j
 \le\sum_{\Delta r_j>0}\Delta r_j
 \le 2\,\#\{j:\Delta r_j>0\}\le 2b.
\]
Equality throughout gives $\Delta r_j\ge0$ at every step. Exactly $b$ steps increase $r$, each by two. They use the whole budget, so every charged deal is between two guards.

Initially no active good is outside. At a first departure the loss $B$ exceeds $R+2T$, and $r$ cannot decrease by the equality above. The departure would have to be charged, which is impossible since a guard--guard deal cannot be the first departure. Thus $\lambda=0$ throughout.

No auxiliary good can enter the active pair either. At the first such entry a swap would send an active good outside the pair. A transfer into the pair would leave $F$ unchanged, could not increase $a$, and could not decrease $r$. It would therefore be charged, although one participant is active. Both possibilities are excluded.

Consequently every change of the active allocation is a legal move of the same family between the two active agents. Only $F$ changes in \eqref{eq:guards}, and it increases strictly. Deleting the remaining deals yields a strict active path.

Conversely execute the $b$ guard deals, the $K$ reward deals and any strict active witness. Only the guard deals are charged. All pair moves are single transfers or single swaps. The number $K$ is independent of the numerical magnitude of $R$, and all score operations have polynomial bit length.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:main}]
Lemmas~\ref{lem:base}, \ref{lem:core} and \ref{lem:guard} give part 1. Taking $b=1$ gives hardness for the positive input-budget version. A cap supplied explicitly can likewise be fixed to one. The reductions use fixed budgets, and the space algorithm stores the input bound in binary. This proves part 3.
\end{proof}

\section{The two relaxations in the conjecture}\label{sec:derive}
\begin{corollary}\label{cor:orig}
Under the prescribed-endpoint semantics of \cite[Definition 8]{dwl}, reachability for the transfer and swap variants proposed on p.~45 of that paper is $\PS$-complete for each fixed nonnegative budget of non-IR deals and for a budget given in binary.
\end{corollary}
\begin{proof}
By the payment calculation in Section~1, each irrational deal contributes exactly one to \eqref{eq:reach}, including equal-welfare deals. Keeping $\F=\CC_k$ and any fixed $b\ge1$ therefore gives the first relaxation by part~1 of Theorem~\ref{th:main}. The uniform reduction covers the constant and size-dependent caps treated in \cite{dwl}. The promised final improvement was checked in both \eqref{eq:score} and \eqref{eq:guards}. Intermediate allocations may have arbitrary welfare, and path length is unrestricted.

For the swap alternative take $b=0$ and $\F=\SSw$ or $\CC_k\cup\SSw$. The pure case was proved in \cite[Theorem 14(a)]{dc}. Lemma~\ref{lem:core} shows explicitly why extra one-way moves preserve the lower bound for the mixed case at zero budget. Taking $b\ge1$ gives the joint relaxation. Part~3 of Theorem~\ref{th:main} handles an input budget. A polynomial-time algorithm for any of these problems would imply $\mathsf P=\PS$.
\end{proof}

\section{Consequences for witness lengths and shortest paths}\label{sec:conseq}
\subsection{One exception can remove an exponential detour}
\begin{theorem}\label{th:exp}
Fix a move family $\F$, a constant transfer cap when applicable, and an integer $b\ge0$. There are two-agent instances on $m$ goods with polynomial-size utilities for which
\[
 d=b+2,\qquad L_b(s,t)=2^{\Omega(m)},\qquad L_{b+1}(s,t)=b+2.
\]
\end{theorem}
\begin{proof}
For $r\ge1$ enumerate all $r$-bit words in reflected Gray order $z_i=i\mathbin{\mathrm{xor}}\lfloor i/2\rfloor$, $0\le i<2^r$. This is a bijection, inverted by prefix XOR from the high bit. Consecutive integers change a suffix of ones and the preceding zero, so their Gray words differ in just one bit.

On $2r$ bits use the vertices
\[
 A_i=(z_i,z_i),\qquad B_i=(z_{i+1},z_i)\quad(0\le i<2^r-1),
\]
also including $A_{2^r-1}$. Assign scores $2i+1$ to $A_i$, $2i+2$ to $B_i$, zero elsewhere. Two distinct $A$ vertices differ in both halves, as do two distinct $B$ vertices. An $A_j$ adjacent to $B_i$ must agree in one half, forcing $j=i$ or $i+1$. Both adjacencies occur. The positive subgraph is exactly an induced path and its endpoint distance along the path is $2(2^r-1)$. The score circuit inverts the two halves and tests equality or succession in polynomial size.

Apply Lemma~\ref{lem:compress} with $c=2$, then Lemma~\ref{lem:rad}. The number of goods is $m=h(b+2r+3)$. The exact length increases by $b+4+\Ham(A_0,A_{2^r-1})$ and the structural distance becomes $b+2$. The guarantee in Theorem~\ref{th:main} applies to any geodesic at budget $b+1$. This proves the claim.
\end{proof}

For $\OO$, this gives the length transition posed in \cite[p.~76]{ext} for every fixed positive allowance $b+1$. The universal allowance for $m\ge1$ goods is exactly $m-1$. Indeed $d\le m$ for single transfers. For the reverse bound transfer all goods between two agents and give every allocation score zero except the target, of score one. Before the first target visit at least $m-1$ steps are ties. This also rules out a universal sublinear allowance, regardless of the length bound.

\subsection{Minimum cost among geodesics}\label{sec:geo}
For $\OO$, $d$ counts the goods whose owners differ at the two endpoints. Minimizing the cost over geodesics then gives the restriction of \emph{Minimal Irrationality} \cite[p.~43, Definition 16]{dwl} to instances satisfying $W(t)>W(s)$.

\begin{theorem}\label{th:geo}
With two agents and a fixed transfer cap when applicable, deciding whether a geodesic of cost at most $b$ exists is $\NP$-complete for every fixed $b\ge0$. It is also $\NP$-complete for the varying budget $b=d-2$, $d\ge2$. For $\OO$ both results hold for general agent counts as well.
\end{theorem}
\begin{proof}
Let $p$ and $q$ count the goods the first agent must acquire and relinquish, respectively. Thus $p=|t_1\setminus s_1|$ and $q=|s_1\setminus t_1|$. For pure swaps require $p=q$, then $d=p$. For transfers alone $d=\ceil{p/k}+\ceil{q/k}$. For their union,
\[
 d=\min_{0\le j\le\min(p,q)}
 \left(j+\ceil{(p-j)/k}+\ceil{(q-j)/k}\right).
\]
On any path with $j$ swaps, the first agent must still acquire at least $(p-j)_+$ goods and relinquish at least $(q-j)_+$ goods by transfers, where $x_+=\max\{x,0\}$. Each transfer serves only one direction. For $j\ge\min(p,q)$ the resulting lower bound is nondecreasing in $j$, since each additional swap saves at most one transfer. For $0\le j\le\min(p,q)$, perform $j$ corrective swaps and batch the remaining transfers to attain the displayed bound. These distances and the general $\OO$ distance are polynomially computable and bounded by $m$ when finite. Guessing the path proves membership.

For fixed $b$, take a CNF formula on $r\ge1$ variables. Use a strict cube instance from $0^{2r}$ to $1^{2r}$, with a pair of bits per variable. Give a word its Hamming weight except at weight $r$, where it gets score zero unless it selects one bit per pair and the selected truth values satisfy the formula. Any geodesic visits weight $r$ and its incoming step is strictly improving there only for a satisfying selection. Conversely one can add the selected bits first, then the others. In Lemma~\ref{lem:rad}, $d=b+2r$ and $L_b=b+L_g$. Thus $L_b=d$ exactly when the cube has a strictly increasing path of length $2r$, as required for the fixed budget $b$.

For $b=d-2$ directly encode the same two endpoints with the block code in Lemma~\ref{lem:rad} and no prefix. Give the target score two, valid codes of satisfying selections at weight $r$ score one, and every other physical state zero. Here $d=2r$. A geodesic within budget needs at least two strict gains, hence must visit a score-one state. A satisfying selection gives a geodesic with just these two gains by flipping whole blocks. The lower bound includes any geodesic through malformed blocks, since none of those states scores one. Apply Lemma~\ref{lem:shift} to both reductions.
\end{proof}

For fixed $d$ and a fixed transfer cap, the branching factor is polynomial, so we can enumerate all length-$d$ paths in polynomial time. For the same fixed $d$ and any fixed $0\le b\le d-2$, unrestricted reachability is $\PS$-complete by part~2 of Theorem~\ref{th:main}.

\section{Large transfers with two agents}\label{sec:large}
For two agents, a large transfer cap can make every finite distance at most $b+1$. The following bounds relate the maximum distance to $m-bk$.

\begin{prop}\label{prop:wide}
Fix an integer $b\ge1$ and a polynomial-time computable cap $1\le k=k(m)\le m$.
\begin{enumerate}
\item If $k\ge2$ and $m\ge bk+3$ for all sufficiently large $m$, two-agent reachability is $\PS$-complete for $\CC_k$ and $\CC_k\cup\SSw$, even with $d=b+2$.
\item At any size with $2\le k\le m$ and $m\le bk+2$, every promised two-agent instance for $\CC_k\cup\SSw$ has a feasible path. For $\CC_k$ the guarantee holds whenever $1\le k\le m$ and $m\le bk+1$.
\end{enumerate}
\end{prop}
\begin{proof}
For the guarantee, let $p,q$ be as in Theorem~\ref{th:geo}. If one is zero, the distance is $\ceil{(p+q)/k}$. This is at most $b+1$ for $m\le bk+1$, and also for $m\le bk+2$ when $k\ge2$. If both are positive, a transfer distance at least $b+2$ requires
\[
 p+q\ \ge\ k\bigl(\ceil{p/k}+\ceil{q/k}-2\bigr)+2\ \ge\ bk+2 .
\]
At equality, each count is one more than a multiple of $k$. One swap leaves $b$ transfers. Apply the $d-1$ guarantee.

The mixed guarantee at $m=bk+2$ needs the condition $k\ge2$. Take $k=b=1$ and move all three goods from one agent to the other. Give the target score one and every other allocation score zero. Swaps preserve bundle sizes, so every path needs at least three moves and costs at least two before its first target visit.

For hardness take a strict instance on $n\ge1$ bits. Choose $m$ polynomially large, at least $4n(b+n+3)$ and above the fixed threshold in the hypothesis. If $k\le4n$, Lemmas~\ref{lem:compress} and \ref{lem:rad} with $c=2$ fit in $m$ goods. Pad all codes and both endpoints to length $m$ with zeros. Include these coordinates in $D$ and treat any nonzero padding as a malformed code. A move still changes $D$ by at most one and code distances are unchanged, so the first-exit argument applies. Suppose henceforth $k\ge4n+1$.

Take disjoint sets $A=\{\alpha,\beta\},P,B$ with $|P|=(b-1)k$ and $|B|=k+1$. Let the initial first bundle be $s=A$ and the target $t=P\cup B$. Leftover goods belong to the second agent at both endpoints. Here $bk+1$ additions and two removals are necessary. In $b+1$ moves with no swaps any removal leaves at most $bk$ additions. With one swap two removals still require a transfer out, and with at least two swaps at most $(b-1)k+2<bk+1$ additions are possible. Batching gives $d=b+2$.

In $B$ use $4n$ goods to encode $x$ by $C_x$, selecting one of two disjoint two-good sets per bit. Define four kinds of distinguished bundles by
\begin{align*}
 e&=P\cup A\cup C_{x_0}, & H_x&=P\cup\{\alpha\}\cup C_x,\\
 z&=P\cup C_{x_1}, & Q_{xy}&=H_x\cup H_y\quad(\Ham(x,y)=1).
\end{align*}
Of these only $e$ can be reached in at most $b$ moves ignoring score. Each requires at least $(b-1)k+2n$ additions, ruling out any swap or outward transfer in $b$ moves. Only $e$ keeps both elements of $A$ and it needs exactly $b$ transfers. Each other distinguished bundle misses an element of $A$.

Set the target score to one. For an integer circuit bound $R\ge\max_x f(x)$ put $J=2R+2$. Give $e$ score $-J-1$, $z$ score $-1$, $H_x$ score $2f(x)-J$, and $Q_{xy}$ score $f(x)+f(y)-J$. Thus each union scores the mean of its two endpoints. Every remaining bundle at distance at most $b$ from $s$ scores zero. All remaining bundles outside this ball have a common score strictly below $e$. The distance test uses the formulas of Theorem~\ref{th:geo}. All distinguished bundles can be recognized by inspecting the bit pairs and the named sets, with at most two circuit evaluations.

If a path avoids $e$ for its first $b+1$ steps, each of these steps is charged. Indeed through step $b$ the score stays zero and the target is too far for step $b+1$. Thus a feasible path first reaches $e$ by step $b+1$, having spent one charge per step up to and including that visit. This forces the visit at step $b$. Thereafter strict gains are necessary. Returning to a zero-score bundle cannot help, because only the target is higher and it is never adjacent to the ball. No exterior nondistinguished bundle other than the target has enough score to be entered.

It remains to check adjacency among distinguished bundles. Removing the common $P$, the four levels $z,H,e,Q$ have sizes $2n,2n+1,2n+2,2n+3$. Within a level, distinct codes or distinct unions differ in at least four coordinates, ruling out swaps. A transfer requires inclusion. From $e$ the only possible distinguished neighbor is $H_{x_0}$, since $e$ contains $\beta$ and $C_{x_1}\ne C_{x_0}$. Only $z$ among the distinguished bundles is contained in $t$ or comparable to it, and the size difference is $k+1-2n\le k$. Each $Q_{xy}$ contains exactly two $H$ bundles, and each of those inclusions is a legal two-good transfer. Thus a strict passage through a union follows an increasing logical edge. The exit $z$ can be entered from $H_{x_1}$ or a union $Q_{x_1y}$, since $C_{x_1}$ must be contained in the predecessor. In the latter case the path either visited $H_{x_1}$ just before the union or came from $H_y$. A strict step from $H_y$ to $Q_{x_1y}$ gives $2f(y)<f(y)+f(x_1)$, so the decoded path can end with the improving flip $y\to x_1$. Conversely a strict path to $x_1$ can traverse the unions and then take $H_{x_1},z,t$. Together with the $b$ transfers to $e$ this proves the reduction. Apply Lemma~\ref{lem:shift}.
\end{proof}

\section{Conclusion}
For circuit utilities and a specified better target, the number of agents matters when the transfer cap grows. At $k=\lfloor m/2\rfloor$ with $m\ge2$, the two-agent transfer distance is at most three by the formula in Theorem~\ref{th:geo}. Two exceptions therefore suffice, while Proposition~\ref{prop:wide} gives hardness at one exception. With the number of agents in the input, part~1 of Theorem~\ref{th:main} gives hardness at every fixed budget.

The distance $d$ bounds the budget needed for reachability but need not bound the length of a feasible witness. At $b=d-2$ the shortest feasible path can have exponential length. At $b=d-1$ every geodesic is feasible.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof presented in this paper. The authors revised and formalized the proof.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}